\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{Simultaneous Unramified Pro-\(p\) Groups with Prescribed Tower Action}
\author{requirebuzz}
\date{}
\begin{document}\maketitle
\begin{abstract}
For any prime \(p\), finitely generated pro-\(p\) group \(\Gamma\), finite \(p\)-group \(P\), and continuous action of \(\Gamma\) on \(P\), we realize \(P\rtimes\Gamma\) over a number field, with \(P\) the maximal unramified pro-\(p\) group over the \(\Gamma\)-tower and \(\Gamma\) the specified inertia complement. The maximal unramified groups of all intermediate fields are simultaneously the nonabelian coinvariants. This gives a classification of finite derived-length patterns in elementary abelian layers, with constant ordinary \(p\)-class groups and their norm maps. A degree bound uses the iterated Frattini length, also at \(p=2\).
\end{abstract}

\section{Statement and reduction}
Write \(\mathcal P(E)=\mathrm{Gal}(L_p(E)/E)\) for the maximal pro-\(p\) group unramified at all finite primes. Work with totally imaginary fields when \(p=2\). For a group \(Y\) acted on by \(D\), write \(Y_D=Y/\langle\!\langle [D,Y]\rangle\!\rangle\), with closed normal closure.
\begin{theorem}
Given the data in the abstract, choose \(K/F\) with group \(\Gamma\), total ramification at the unique \(p\)-prime and no other ramification. Then
\[
 \mathrm{Gal}(L_p(K)/F)=P\rtimes\Gamma
\]
with the prescribed action and inertia and decomposition both \(1\rtimes\Gamma\). For every closed \(U\le\Gamma\) one has \(\mathcal P(K^U)=P_U\), with unramified field inside \(L_p(K)\) cut out by the normal closure of \(U\) in \(P\rtimes U\). A specified epimorphism \(\Gamma\to\mathbb Z_p\) can give the cyclotomic quotient. For odd \(p\) with \(\Gamma=\mathbb Z_p\), the cyclotomic construction can be totally real. For open \(U\), the usual \(p\)-class group is \((P^{\mathrm{ab}})_U\), with quotient norms and coset-sum ideal extension.
\end{theorem}
Let \(r=d(\Gamma)\), \(m=\log_p|P|\), \(l=\min\{j:\Phi^j(P)=1\}\), \(s=r+2m+2\), and let \(p^a\) be the least power at least \(10s^2\). Then the base degree is at most \(2p^{a+l}\) for odd \(p\), and \(2p^{a+2l}\) for \(p=2\). The leading 2 is unnecessary in the totally real version.

For a finite totally ramified-at-one-prime step \(E'/E\), inertia splits the relative group \(D\) off \(\operatorname{Gal}(L_p(E')/E)\): inertia maps isomorphically since \(L_p(E')/E'\) is unramified. Its normal closure kills exactly the ramification, so the maximal unramified group at \((E')^{D'}\) is \(\mathcal P(E')_{D'}\) for each \(D'\le D\). This uses the reverse inclusion given by unramified base change. There is also a stopping lemma: if \(Y_{\Phi(D)}\to Y_D\) is an isomorphism, then \([D,Y]=1\). For \(C\) the closed normal group generated by these commutators, in \(C/\overline{C^p[C,Y\rtimes D]}\) each commutator map \(d\mapsto[d,y]\) is a homomorphism, hence kills \(\Phi(D)\); the assumed equality of relations makes the quotient zero. A nonzero \(C\) maps nontrivially to some finite \(p\)-quotient, where its Frattini quotient has nontrivial coinvariants under the finite \(p\)-group. This is a contradiction.

Put \(U_0=\ker(\Gamma\to\operatorname{Aut}P)\), \(V=\Phi(U_0)\) and \(G=\Gamma/V\). It suffices to construct a finite extension \(N/F\) with group \(P\rtimes G\), decomposition and inertia \(G\), unramified outside \(p\), \(A(N)=0\), and \(N^P=K^V\). Indeed \(L_p(K^V)=N\), as any nontrivial pro-\(p\) unramified extension of \(N\) would have a degree-\(p\) quotient. For each open normal \(W\subseteq V\), put \(Y=\mathcal P(K^W)\). Its coinvariants under \(U_0/W\) and \(V/W=\Phi(U_0/W)\) both equal \(P\), so the stopping lemma gives \(Y=P\). Moreover \(N\) meets \(K^W\) exactly in \(K^V\) by unramifiedness versus full ramification, and \(L_p(K^W)=NK^W\). Restrictions are compatible with the inertia sections.

The infinite descent used here is exact: a finite Galois \(p\)-extension on the union descends with unchanged group to a finite layer by descending the finitely many coefficients and embedding all required intersection data. If it is unramified on the union, its descended version becomes unramified at sufficiently high finite levels. To see the latter, only finitely many initial primes can ramify. Choose an inertia group in the absolute group for each, and parametrize conjugates by the compact absolute Galois group. In the fixed finite Galois quotient impose nontrivial action of the inertia element and impose that its conjugate lies in the absolute group at the finite layer. These are nested compact conditions; persistence at every finite level would imply ramification on the union. Thus \(L_p(K)=NK\); killing the inertia at \(K^U\) gives the claimed formula also for nonnormal \(U\). Abelianization gives norms, and the equality of extension of an ideal norm with the sum of all its translates in a dominating normal layer gives the coset-sum extension by grouping translates into cosets. This last step uses surjectivity of upper norms, not injectivity of extension on class groups.

\section{Interim setup and the unit bound}
Maintain \(N/F\) with group \(H=Q\rtimes D\), decomposition and inertia \(D\) at the sole \(p\)-prime, no other ramification, and \(A(N)=0\). Here \(Q\) is the current \(p\)-group quotient and \(D\) the current vertical finite quotient. Write \(k=\mathbb F_p,R=k[H]\), \(U_N\) for ordinary units modulo \(p\)-th powers, \(T_N\) for \(p\)-units modulo \(p\)-th powers. Let \(b(H,D)=\dim\ker(H^2(H,k)\to H^2(D,k))\). There are at least
\[
 r_1(F)+r_2(F)-1-d(H)-d(D)-b(H,D)
\]
free \(R\)-summands in \(U_N\), split in \(T_N\). Here are the details. Write \(J\) for the image of bottom ordinary units, of dimension at least \(r_1+r_2-1-d(H)\) by Kummer theory when \(\mu_p\) is present and by uniqueness of roots otherwise. Take independent dual functionals on \(J/L\), where \(L\) is the group-norm image of \(U_N\), and extend them to upper units. Realize each by a different prime splitting completely, using Kummer--Chebotarev; a zero functional still allows a nonzero residue character of the entire residue field. The sum of conjugate local characters vanishes on upper ordinary units because it factors through \(L\). Thus global reciprocity gives a unique invariant global character unramified at \(p\), uniqueness using \(A(N)=0\). Transgression gives classes in the relative kernel of dimension \(b(H,D)\): locally unramified characters descend over a totally ramified extension. Any combination with trivial transgression descends to \(F\) by the five-term sequence. At \(p\) the descending character's inertia factors through \(D\), of dimension at most \(d(D)\); reciprocity on bottom units then says the corresponding combination lies in at most that many independent directions. Hence \(\dim J/L\le b(H,D)+d(D)\). Linearly independent images under group norm give injections of free \(R\)-summands (any nonzero kernel contains an invariant); the group algebra is self-injective, even in \(T_N\). Also \(b(H,D)\le c(d(D)+c+1)\) with \(c=\log_p|Q|\): filter \(Q\) by \(H\)-central order-\(p\) kernels, use the total-degree-two terms of the Lyndon--Hochschild--Serre sequence, and note that restriction to \(D\) always splits.

The reciprocity criterion used here and below is as follows: prescribing local multiplicative characters on the \(p\)-places and on units elsewhere extends globally if and only if their sum vanishes on the virtual units (elements with valuations divisible by \(p\) outside the specified set; divide out uniformizer \(p\)-th powers). This follows by examining relations from principal ideles modulo \(p\)-th powers. In \(N\) the virtual units coincide with the relevant unit or \(p\)-unit space by \(A(N)=0\). Chebotarev in the Galois closure of the Kummer field realizes any functionality on a specified finite-dimensional subspace of \(N^\times/N^{\times p}\) by a residue character at a prime split in \(N(\mu_p)/F\). For one split orbit the resulting \(R\)-linear residue row is
\[
 z\longmapsto\sum_{h\in H}\chi(h^{-1}z)h .
\]
Prescribing the coefficient of the identity in this row prescribes the whole \(R\)-linear map.

\section{Lifting one elementary kernel with prescribed local section}
Given a \(D\)-equivariant elementary abelian kernel \(A\) of \(Q'\to Q\), seek a lift to \(\widetilde H=(Q'\rtimes D)\times C_p\). Its kernel over \(H\) is \(B=A\oplus k e\) with the final summand trivial. The desired local lift at \(p\) uses the standard section of \(D\) and a nonzero unramified \(e\)-character; all off-\(p\) ramification is to be at split primes of \(N/F\).

For odd \(p\) we work without \(\mu_p\). Split \(B\) by an \(H\)-composition series and lift one central \(k\)-kernel at a time. These embedding problems have local solutions: at \(p\) use the stated section; at previously added split primes the image lies in the elementary abelian kernel quotient, so choose a linear section; elsewhere use an unramified lift. The global degree-two obstruction vanishes by restriction to \(F(\mu_p)\), the Brauer local-global principle, and injectivity of restriction of degree prime to \(p\). Match the \(p\)-lift and kill any undesired inertia by twisting. A possible failure of the reciprocity criterion on virtual units is corrected by adding a split prime: bottom virtual units inject in \(N^\times/N^{\times p}\) since an upper \(p\)-th root is unique. Hence the Chebotarev prescription above applies. Repeating gives the desired weak lift.

For \(p=2\), start the step with a reserved direct \(C_2\) factor: \(N/F_0\) has group \(H\times C_2\), inertia \(D\times C_2\), and take \(F=N^H\). Give \(B\) and its dual \(B^\dagger=\mathrm{Hom}(B,\mu_2)\) the action from projection to \(H\). Choose a finite set of odd primes \(T_0\) completely split in \(N/F_0\), and let \(T\) consist of their primes in \(F\). It can be chosen so that a global \(H^1(F,B^\dagger)\) class unramified outside \(2,T\) and zero at \(T\) inflates from \(H\). Indeed it is unramified outside 2, a finite-dimensional space; each noninflated class restricts nontrivially to \(G_N\) and a nonzero value can be detected at a further split prime of \(F_0\) using Chebotarev in a finite Galois closure. Hence all these tested annihilator classes are restrictions from \(F_0\), using projection \(H\times C_2\to H\).

On \(F_0\) form the obstruction with local lifts (standard at 2, zero on \(T_0\)) in compact-support \(H_c^2(B)\): it is the extension cocycle with chosen local trivializations. Its restriction to \(F\) pairs to zero against the annihilator of local changes at \(T\), since both classes are restrictions and local invariant sums multiply by \([F:F_0]=2\), which kills the pairing values. Finite-coefficient Poitou--Tate duality and transposition of localization with the connecting map therefore put the obstruction in the image of the local \(H^1(B)\)'s at \(T\). Modify only these local lifts to kill it. All fields are totally imaginary; no real local term matters. At the sole 2-prime adjust by one \(B\)-conjugation to obtain the exact specified local lift. The prescribed unramified coordinate remains nonzero upon the fully ramified quadratic base change. This argument is the reason ordinary Frattini length can be used at 2, rather than restricting to central kernels.

\section{Replace the tame orbits and force maximality}
For a weak lift, its off-\(p\) inertia over \(N\) has the form \(\partial_o\lambda_o:T_N\to B\), with residue rows \(\lambda_o:T_N\to V_o=R^{t_o}\) and inertia-vector map \(\partial_o\). Let \(\partial:V\to B\) be a chosen surjection from a finite free module, and put \(W=\ker(-\partial_o,\partial)\) in \(V_o\oplus V\). Suppose a proposed residue map \(\lambda:T_N\to V\) gives \((\lambda_o,\lambda)=gf\) through a free \(R\)-module with \(g\) taking values in \(W\). Realize \(f\) by auxiliary split primes and choose local characters with values in \(V_o\oplus V\) on old and new primes, minus \(g\) of the auxiliary rows. Their sum vanishes on \(T_N\), so reciprocity extends uniquely to a global equivariant character on \(G_N\), zero at \(p\). Lift via the five-term sequence since \(V_o\oplus V\) is free and has vanishing \(H^2(H,-)\). Its restriction at \(p\) factors through \(D\), so subtract a coboundary using \(H^1(D,V_o\oplus V)=0\). Pushing forward by \((-\partial_o,\partial)\) and twisting the original lift removes old and auxiliary primes, and realizes the new inertia exactly.

We can ensure this factorization and \(\lambda(U_N)=\ker\partial\) if enough free summands are available. Lift \(\partial_o\) to a map \(j:V_o\to V\), set \(\lambda=j\lambda_o\) on a complement of free summands \(C_0\subset U_N\), and map \(C_0\) onto \(\ker\partial\). This works because \(\partial_o\lambda_o\) kills ordinary units by reciprocity and the unramified restriction at \(p\). The complement factors through the graph of \(j\); the free summands themselves supply the second factorization. The kernel needs at most \(t+b\,d(H)\) generators when \(V=R^t\) and \(b=\dim_k B\): write the \(t\) basis elements in terms of lifts of a \(k\)-basis, and impose relations describing the \(d(H)\) generators acting on those basis lifts.

Choose a basis \(c_1=e,c_{i+1}=e+a_i\) with \(a_i\) a basis of \(A\). Give \(V\) generators \(x_i,y_{ij}\) (\(i<j\)), whose images are \(c_i,c_j\) respectively; \(t=b+\binom b2\). First realize the \(y_{ij}\) split orbits. Their prime powers with exponent \(h_N\), the class number prime to \(p\), have generators \(\alpha_{ij}\) whose independent conjugate valuations are independent of \(T_N\). When realizing the \(x_i\) rows, prescribe also their values on these generators. Reciprocity at \(w_{ij}\) modulo its inertia \(kc_j\) then sets its Frobenius to \(c_i\) modulo \(kc_j\): the own valuation contributes \(h_N\) times Frobenius, the other \(y\) orbits are already known, the \(p\)-places give zero, and the \(x_i\)-contributions range independently in the span of the full basis. Thus the upper field \(N'\) over \(N\) has inertia spanning \(B\) and the designated decomposition planes \(\langle c_i,c_j\rangle\). This arrangement uses the split-prime/decomposition-plane idea of Kim, with the following maximality check.

The maximal elementary abelian extension of \(N\) unramified away from the new tame primes (unramified at \(p\)) is already \(N'\), because the inertia space is \(V\), and its unit relation space is \(\ker\partial\). If \(A(N')\ne0\), an invariant nonzero unramified character yields a central extension of \(B\) by \(k\). At every designated plane, the inertia remains of order \(p\) and is central in the \(p\)-decomposition group; hence lifts of every basis pair commute. The central extension is abelian, and it is generated by order-\(p\) inertia since \(A(N)=0\). It is therefore elementary abelian, contradicting maximality. Thus \(A(N')=0\). Pass to the fixed field \(F'\) of \(Q'\rtimes D\); \(F'/F\) has degree \(p\) and is inert at \(p\), and every tame inertia maps isomorphically to the external \(C_p\), since each basis vector has external component one. Hence \(N'/F'\) is unramified off \(p\), and its \(p\)-inertia and decomposition are again \(D\). Base changing the entire vertical tower by this inert extension preserves its group and total ramification.

\section{Initiation and degree bound}
A starting imaginary quadratic field \(J\) with one \(p\)-prime, no \(p\)-class group and free maximal pro-\(p\) group of rank two unramified outside \(p\) is \(\mathbb Q(i)\) for \(p=2\) or \(p\equiv3\bmod4\), and \(\mathbb Q(\sqrt{-u})\) otherwise for the least quadratic nonresidue \(u\). The latter class-number bound follows from \(u\le\sqrt p\), Minkowski and the divisor bound as in the arithmetic realization lemma in the companion common-CM-base paper. The abelianization is \(\mathbb Z_p^2\) by local units and reciprocity; for 2 the local roots \(\mu_4\) are already global. Every finite central \(k\)-embedding problem has weak lifts at the non-\(p\) primes; at odd \(p\) the local \(H^2(k)\) is zero with no \(\mu_p\), and at 2 the sole possible local Brauer obstruction vanishes by reciprocity. Remove extraneous inertia by the virtual-unit test: at odd \(p\) the ordinary units modulo \(p\) vanish; at 2 the generator \(i\) is not a square in \(\mathbb Q_2(i)\), so one can adjust its evaluation at the permitted 2-prime. Thus \(H^2\) of the maximal restricted group is zero and the group is free. Its \(p\)-inertia is the whole group because any proper inertia in a pro-\(p\) group sits in an index-\(p\) subgroup and would produce an unramified cyclic extension. All its finite layers have trivial \(p\)-class group by unramified base change and normal closure in a finite \(p\)-normal layer.

Take the degree \(p^a\) cyclotomic layer of \(J\) as starting base; by Schreier its free rank is \(1+p^a\). Surject onto \(\Gamma\) with \(l\) additional trivial-action direct \(C_p\)'s if \(p=2\); use a basis adapted to the specified cyclotomic epimorphism if requested. For the odd totally real cyclic case instead start with the cyclotomic tower of \(\mathbb Q\), whose finite layers have trivial \(p\)-class groups by one-prime norm descent. Induct along the Frattini series of \(P\); at 2 spend one reserved factor before each step as above. The unit bound is enough: throughout \(d(D)\le r+m,\ d(H)\le r+2m,\ b\le m+1,\ r_1+r_2-1\ge p^a-1\), and the needed \(t+b\,d(H)\) is bounded by \(p^a-1-2s-m(s+1)\). Each step spends one inert degree-\(p\) base change, and at 2 one further reserved degree-\(p\) step. This yields the claimed degree estimates and finite stopping problem. In the odd totally real case, total reality is preserved by odd-degree cyclic changes; the designated cyclotomic quotient is preserved by the inert base changes.

\section{Tower-length consequences}
For a finite \(p\)-group, degree-by-degree Hilbert \(p\)-class towers correspond to its derived series. Thus length is its derived length. For a cyclotomic one-prime tower with finite top unramified group and all usual norm maps isomorphisms, the possible lengths are identically zero, or positive nondecreasing and eventually constant, with the additional rule that if the first two values are one then all are one. Necessity is the coinvariant quotient formula, the finite action, and the stopping lemma (at the first two abelian layers the comparison is a norm isomorphism).

For sufficiency, choose for each \(d\ge1\) a finite \(p\)-group \(H_d\) of length \(d\) with abelianization \(M=(C_p)^3\). The free product of three copies of \(C_p\) has abelianization \(M\) and its kernel is a nonabelian free group of finite \(p\)-power index; residual \(p\)-finiteness of this kernel, passing to the core, keeps derived words of arbitrarily high index. Quotient by the \(d\)-th derived subgroup. The regular wreath product \(H_d\wr C_{p^i}\), with the \(\mathbb Z_p\)-action by the cyclic shift conjugation, has length \(1\) at level zero, \(2\) at \(1,\ldots,i-1\), and \(d+1\) thereafter. Indeed killing the action of the shift's \(p^n\)-th power identifies distinct commuting coordinate copies along its orbits, making each retained copy abelian if \(n<i\). When \(n\ge i\) the full wreath remains and its commutator projects onto each copy of \(H_d\). These wreath products have abelianization \(M\times C_{p^i}\) with trivial action. Taking one constant \(H_{h_0}\) and a wreath witness for each \(i\) realizes any allowed sequence with \(h_1\ge2\), by taking the maximum of lengths; for the all-one case take the same total abelianization itself. Use two free factors \(C_p*C_p\) for odd \(p\) and \(C_2*C_4\) at 2 and conjugation by a generator of order \(p\) to obtain a jump from one to arbitrary finite length at the first layer, with the indicated rank-two abelianizations. For odd \(p\) these examples totally capitulate from each layer to the next by the coset-sum formula.

In rank \(r\) prescribe an allowed cyclotomic length sequence for a representative \(\pi_\ell:\Gamma\to\mathbb Z_p\) of each projective mod-\(p\) direction \(\ell\), with common bottom value and a common eventual threshold. Take direct products of the preceding wreaths for each direction, acted on via \(\pi_\ell\). An off-direction linear form is surjective on \(\pi^{-1}(p^n\mathbb Z_p)\), so its factor becomes abelian; the same-direction form has image \(p^{\min(n,c)}\mathbb Z_p\), where \(c\) is the last common layer of the two marked quotient towers. Thus every direction has its designated sequence up to its last common layer, and is constant thereafter. All norm diagrams are constant: the group abelianization and the action are fixed independent of the positive pattern for fixed threshold.

For a finite abelian quotient \(D\), prescribe positive antitone lengths \(b(U)\) for all subgroups \(U\), with \(b(U)\ge2\) for proper \(U\). Use a constant \(H_{b(D)}\), and for every proper \(U\) the regular wreath \(H_{b(U)-1}\wr (D/U)\), acted on by conjugation via \(D/U\). At subgroup \(V\) its length is \(b(U)\) if \(V\le U\), at most two otherwise, and one if the image is all of \(D/U\). The maximum is \(b(V)\). For general finite abelian \(D\) with norm isomorphism, a necessary additional constraint when values one are allowed is \(b(U)=1\) iff \(b(U+pD)=1\), by the stopping lemma applied to \(D/U\).

For elementary abelian \(D\), the restriction \(b(U)\ge2\) at proper subgroups can be deleted. For each \(C=D/U\ne0\) identify \(C\) with the additive group of \(k'=\mathbb F_{p^{\dim C}}\). In \(\mathrm{SL}_3(k'[[t]])\) let \(P_i\) be the \(t^i\)-congruence group. Its graded quotients are \(\mathfrak{sl}_3(k')\), using elementary matrices and determinant-one diagonal lifts. This Lie algebra is perfect in every characteristic: off-diagonal units arise by brackets with a third index, and diagonal differences by opposite off-diagonal brackets. Thus \([P_i,P_j]=P_{i+j}\) as closed groups, by lifting the full grade in every degree \(m\ge i+j\) via \([P_i,P_{m-i}]\). The \(d\)-th derived series is controlled by \(P_{2^d}\). The substitutions \(t\mapsto t/(1+at)\) give the \(C\)-action, trivial on \(P_1/P_2\). For \(a\ne0\), on a matrix \(1+tX+O(t^2)\) the difference has degree-two term \(-aX\), spanning \(P_2/P_3\). Its closed normal span is \(P_2\), since in the quotient the commutator equals its commutator with the full group and every finite \(p\)-quotient is nilpotent. Thus the block \(P_1/P_{2^{b(U)-1}+1}\) has length \(b(U)\) and abelianizes as soon as any nonzero element of \(C\) is killed. Substitute these blocks for the wreaths above. Their common abelianization with the constant block is elementary abelian of rank \(3+8\sum_{U<D}\dim(D/U)\), with trivial action; all proper ideal extensions are zero. The required and sufficient positive patterns are exactly antitone, while a zero forces the entire pattern zero.

Finally for trivial action and \(P=(C_p)^m\), the minimum base degree has order \(m^2\) for fixed \(p,\Gamma\). The upper bound follows since \(l=1\). For the lower bound \(\mathcal P(F)=P\). The central extension space \(H^2(P,k)\) injects into the dual of the ordinary virtual units: every local unramified lift exists; a global lift by Brauer reciprocity gives a local inertia defect, well-defined on virtual units by reciprocity. A zero defect admits an everywhere unramified lift, which factors through \(P\) and splits the extension. This map is linear by Baer sum. Hence
\[
 m(m+1)/2\le r_1(F)+r_2(F)-1+\mathbf 1_{\mu_p\subset F}+m.
\]
In particular \([F:\mathbb Q]\ge m(m-1)/2\), and at \(p=2\) the totally imaginary bound gives \(m(m-1)\).

\paragraph{Provenance and scope.}
Ozaki's finite-group realization over one field and his one-variable finite module realization are antecedents, as are the split-prime techniques of Hajir--Maire--Ramakrishna, Kim's degree estimates in the odd-prime unacted setting, and the prescribed split-prime problem of Maire--Sankara. The new scope is the prescribed action, inertia complement, possible cyclotomic quotient, and simultaneous intermediate groups and length classifications. Compact-support duality in the two-primary step uses the standard finite-coefficient case of Lim. No result about general infinite torsion modules or equivariant main conjectures is claimed. These existence constructions do not compute numerical defining fields.

\noindent AI tools used: ChatGPT
\end{document}